\documentclass[envcountsame]{llncs}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\newcommand{\E}{\mathbb E}
\newcommand{\sgnset}{\{-1,1\}}
\newcommand{\botout}{\perp}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\clip}{\operatorname{clip}}
\newcommand{\rnd}{\operatorname{rnd}}
\newcommand{\gap}{\operatorname{gap}}
\hypersetup{pdftitle={Oblivious Transfer from Computationally Private Inner Products with Fourth-Root Error}}
\begin{document}
\title{Oblivious Transfer from Computationally Private Inner Products with Fourth-Root Error}
\author{Zhaoqian Liu\thanks{\href{mailto:zhaoqianliu@link.cuhk.edu.cn}{\email{zhaoqianliu@link.cuhk.edu.cn}}} \and Renwen Ma}
\institute{}
\hypersetup{pdfauthor={Zhaoqian Liu and Renwen Ma}}
\maketitle
\thispagestyle{plain}
\begin{abstract}
Haitner et~al. (CRYPTO 2025) showed how to construct oblivious transfer
(OT) from a sufficiently accurate two-party protocol for estimating inner
products under computational differential privacy (CDP). We improve their
result by increasing the tolerable additive error from $O(n^{1/6})$ to
$O(n^{1/4})$, where $n$ is the input dimension. Our result holds for fixed
privacy parameters under nonuniform CDP and requires the protocol to
achieve the prescribed accuracy with probability at least $0.999$ on
independent uniform inputs. The main technical challenge is to randomize
sufficiently many input coordinates to ensure unpredictability while
concealing the randomization from the other party. We develop a new
analysis that exploits Fourier orthogonality over random masks by
aggregating the signed effects of individual coordinate refreshes before
bounding their magnitude. This allows us to hide $\Theta(n^{1/2})$ refresh
operations, overcoming the $O(n^{1/3})$ limitation of the previous
analysis. Together with a new reconstruction argument based on clipping,
this yields an approximate weak erasure channel (AWEC) from a single
invocation of the inner-product protocol, which in turn implies
semi-honest OT. We further establish a matching conditional lower bound
for a class of universal one-call reductions that employ a fixed,
independent masking distribution and output the resulting partial inner
product. Under a secure evaluation assumption, we show that no such
reduction can achieve a better exponent, even when coordinates are
rewritten adaptively. Both the constructive reduction to AWEC and the
conditional lower bound are formally verified in Lean~4.
\end{abstract}

\noindent\textbf{Predominantly AI-generated work.}
Humans posed the problem and guided the research. AI systems did most
of the technical work, including the mathematical arguments, Lean
formalization, reference code, drafting and review.
Zhaoqian Liu proposed the original research problem.

\section{Introduction}

Alice and Bob each hold $n$ signs. Suppose they can estimate their
inner product while hiding the effect of changing any one sign from
the other party. What cryptographic power does the estimate confer?
For independent uniform inputs even the constant zero has root mean
square error $\sqrt n$. The interesting question is how far below this
scale one must go to force a general cryptographic primitive.

Haitner, Mazor, Silbak and Tsfadia~\cite{hmst22} connected accurate
two-party computation under computational differential privacy (CDP)
to key agreement. Haitner, Mazor, Silbak, Tsfadia and Yan
(HMSTY)~\cite{hmsty25} obtained the stronger conclusion of oblivious
transfer (OT) at high confidence and additive error of order $n^{1/6}$.
Kilian's completeness theorem~\cite{k88} makes OT sufficient for
general secure computation.
The intermediate task in their construction is particularly revealing.
Alice generates a number. With probability one half Bob learns it
up to a small error. Otherwise he must be unable to approximate it
even with a thousand times as much error. Alice should have little
idea which occurred. This is an approximate weak erasure channel (AWEC).
One invocation of the inner-product protocol produces one AWEC sample.
The subsequent conversion to OT can require many independent
samples~\cite[Sec.~4]{hmsty25}.

\paragraph{Two questions about the same message.}
In the HMSTY construction Alice reveals some of her signs and asks
Bob for his signs on the complementary set $H$. She outputs the inner
product on $H$. Bob can subtract the revealed contribution from the
estimate to learn this partial sum. To erase, he instead refreshes
some of the signs in his reply. How many can he refresh before Alice
notices? How many must change before Bob loses track of the sum?

We answer both questions at the scale relevant for this construction.
At fixed privacy level, order $\sqrt n$ random refresh draws can be
hidden. In a single ideal calibration experiment at sufficiently
large radius $L$, a low prediction probability forces more than $L^2$
actual changes on most erasures. If the number of changes routinely
exceeds $\sqrt n$ by a large factor, Alice detects erasure. This remains true when Bob decides
\emph{which} signs to change after seeing his estimate. The two
constraints meet at $L$ of order $n^{1/4}$.

\paragraph{Results and scope.}
Theorem~\ref{thm:ot} uses one source invocation and two more messages.
For fixed $\varepsilon\ge0$ and $0<\xi<1$, assume complete-view
nonuniform $(\varepsilon,\xi e^\varepsilon/n)$-CDP and success at
least $.999$ on uniform inputs. The sufficient error is
$c e^{-3\varepsilon/4}n^{1/4}$ for an explicit absolute $c>0$.
For a direct comparison with~\cite[Def.~4.2 and Claim 5.7]{hmsty25},
set $\xi=e^{-\varepsilon}/3$. Both results then use
$\delta=1/(3n)$ and nonuniform CDP. The improvement in the sufficient
error is a factor of order $n^{1/12}$ at fixed $\varepsilon$.
HMSTY also handle growing $\varepsilon$ and give a uniform black-box
reduction. Our proof uses nonuniformity to fix individual neighboring
inputs, sample batches and comparison thresholds. We leave their
uniform-distinguisher variant~\cite[footnote 1]{hmsty25} open at the
larger radius.

Theorem~\ref{thm:adaptive-wrapper-r3} gives a converse for fixed
$\varepsilon>0$. For an independent mask with the same law across sources define
$M=\E[|H|(1-|H|/n)]$. Under a stated secure evaluation assumption a
wrapper that works for every eligible source must satisfy
$L^4\le B_\varepsilon(1+M)$. The uniform mask has $M=(n-1)/4$, so
the exponents match. A mask omitting at most $t$ coordinates has
$M\le t$, even when the set of omissions varies. Thus always revealing
almost all of Bob's signs may be just as limiting as revealing very
few. The converse leaves open multiple source calls, different
outputs for Alice, and reductions that avoid erasure altogether.

\subsection{Where the extra exponent comes from}

Write $k$ for the number of independent refresh draws. In the
overview of~\cite[Sec.~2.2, Lemma 2.3]{hmsty25}, a visible difference
after $k$ draws gives a single-coordinate signal of order $1/k$.
Converting the signal into a predictor leaves an exceptional
probability of order $k^2/n$. The comparison needed to contradict
privacy is then $1/k>(1+e^\varepsilon)k^2/n$, up to constants and the
additive slack. This yields the cube-root constraint on $k$.

The hybrid argument and conditioning on mask membership already
appear in~\cite[Secs.~2.3 and 6.1]{hmsty25}. The difference here is
what we compare under privacy. We keep the sign of the difference until \emph{after} summing the
refresh steps. Fix the entire source view and the string shown
through the mask. The effect on a test of including coordinate $i$
in the mask is a real number $g_i$. These effects are twice the
first-level Fourier coefficients of one bounded function of the
mask, so $\sum_i g_i^2\le1$. A telescoping identity expresses the
whole distinguishing gap as $k/4$ times a difference of two mean
scores. Under a consistent view the mean absolute score is at most
$1/\sqrt n$. Under a neighboring view we apply privacy just to
$(|g_i|-t)_+$, whose consistent expectation is at most $1/(4tn)$.
Taking $t$ of order $1/k$ leaves a term of order $k^2/n$ in the
\emph{final gap}, where it need only be small compared with a
constant. Section~\ref{sec:alice} implements this argument on a
single live view using Boolean tests.

HMSTY use the reconstruction method of~\cite{hmst22} for Bob.
We give a direct proof using a second orthogonality argument. With $m$ visible
refreshed positions fixed, a predictor must estimate an inner
product of $m$ unknown signs against $m$ fresh signs. We clip its
residual and omit one summand. When the estimate is close, the
omission pushes the residual in the direction of the omitted sign.
The total squared correlation of the original clipped residual with
the fresh signs is bounded by one. Thus the push dominates on most
coordinates when $\sqrt m$ is a large multiple of $L$. A separate
test decides when to abstain, so that even rare successful predictions
contradict multiplicative privacy. Section~\ref{sec:bob} gives the
finite calculation, including the cost of this decision.

\paragraph{Why a converse needs a special source.}
An arbitrary CDP source need not help Alice recognize that any signs
changed. Our witness gives her randomized reports of Bob's signs
\emph{and} a noisy count of their aggregate agreement. Subtracting the
appropriate fraction of this count centers her comparison with the
reply. Its variance is controlled by $M$, while each edit shifts its
mean by a constant. Meanwhile Bob sees a noisy aggregate, leaving the
hidden signs exchangeable given their sum. Both facts hold in one
experiment. This permits the finite comparison
in~\eqref{eq:adaptive-explicit-r3} without assuming that the edits
are independent of Bob's information.
\subsection{Related work}\label{sec:related}

\paragraph{Who sees the estimate?}
For sign vectors, $\ip xy=n-2d_{\rm H}(x,y)$, where $d_{\rm H}$ is
Hamming distance. A coordinate flip changes this inner product by two.
A trusted curator can therefore add noise calibrated to sensitivity
two~\cite{dmns06}. When the inputs reside with different parties,
their local records matter as well. Early work studied computations
on vertically partitioned data~\cite{dn04} and the distributed
generation of noise~\cite{dkmmn06}. Beimel, Nissim and Omri~\cite{bno08}
asked when designing the statistic and protocol together can improve
on securely evaluating a prescribed statistic.

Under information-theoretic two-party privacy, the corrected paper
of McGregor et al.~\cite{mmprtv10} gives error lower bounds for
Hamming distance within logarithmic factors of $\sqrt n$ at fixed
privacy level. Its approximate privacy result assumes $\delta=o(1/n)$,
which excludes our comparison point $\delta=1/(3n)$. Haitner, Omri
and Zarosim~\cite{hoz16} also limit the accuracy attainable with a
random oracle. Here we take the private protocol as given and ask
what one can compute from it.

\paragraph{What primitive follows from accuracy?}
For Boolean tasks, Goyal et al.~\cite{gmp13} related gains over
information-theoretic accuracy to one-way functions.
For functions containing an XOR on neighboring inputs, Goyal et
al.~\cite{gkmps16} derived OT in suitable accuracy regimes.
Haitner et al.~\cite{hnoss20} use a dichotomy for two-party
correlations to derive key agreement secure for infinitely many
security parameters from sufficiently accurate private XOR.
Haitner et al.~\cite{hr19} obtain OT from bit channels with sufficient
agreement relative to their log-ratio leakage and sharpen the accuracy
threshold for private XOR. Passing from an approximate inner product
to agreement on a bit requires care. The parity of $\ip xy$ is fixed
by $n$, and adding two flips the next bit. Once $L\ge2$, the guarantee
$|O-\ip xy|\le L$ permits this shift on every successful execution.

For the inner product, the key-agreement result of~\cite{hmst22}
allows lower success probabilities and assumes an estimate available
in the transcript. HMSTY~\cite{hmsty25} obtain OT at high confidence
even when only one party receives the estimate. We use this latter
interface. The larger error radius in Theorem~\ref{thm:ot} comes from
the comparison before amplification, so the same published AWEC
conversion applies at both radii.
\section{One call from a private inner product to erasure}\label{sec:forward}

\paragraph{Source.}
Let $\kappa$ be the security parameter. The positive integer
$n=n(\kappa)$ tends to infinity, is polynomially bounded, and is public
and efficiently computable. On inputs $x,y\in\sgnset^n$ a two-party
protocol produces complete local records $W_A(x,y),W_B(x,y)$ including
inputs, private randomness, messages and local outputs. In particular
Bob receives a numerical estimate $O$. Records have fixed injective bit encodings of polynomial
length. The channel views include these bits verbatim. Bob can compute
the rounded and clipped estimate in polynomial time, for example from
a signed fixed-point output. Alice may receive auxiliary output. A superscript
$(i)$ flips sign $i$.

We use the indistinguishability formulation of
CDP~\cite{mprv09} with nonuniform tests. For every polynomial-size Boolean circuit
family $T$, eventually for all $x,y,i$,
\begin{equation}\label{eq:cdp}
 \Pr[T(W_A(x,y))=1]\le
 e^\varepsilon\Pr[T(W_A(x,y^{(i)}))=1]+\delta,
 \qquad \delta=\xi e^\varepsilon/n .
\end{equation}
The analogous inequality holds for $W_B$ with $x$ flipped. Both
orders are included. For each polynomial size bound these inequalities
eventually hold for all circuits of that size simultaneously. Otherwise
one could choose a violating circuit at each offending length, forming
one nonuniform family. Consequently we may fix arbitrary auxiliary
coins and advice within a common polynomial bound, apply privacy, and
then average. The live input to each such test is \emph{one} source
record.

Two choices in this definition matter. We protect each party's entire
record, one of several privacy requirements in distributed
computation~\cite{survey25}. For fixed $\varepsilon$ and $\xi>0$,
the polynomial bound on $n$ makes the allowed slack $\delta$ at least
inverse polynomial in $\kappa$.
Relations between definitions of CDP depend on the parameters in this
regime~\cite{mr26}. The joint simulation used in
Section~\ref{sec:quarter-calibration} is a separate assumption on the
implementation of one particular functionality.

\paragraph{Target.}
In an input-free channel Alice outputs an integer $A\in[-n,n]$ and
Bob outputs an integer $B$ in that range or $\botout$. Write
$E=\mathbf 1_{\{B=\botout\}}$ and let $V_A,V_B$ be the respective
complete channel views. Following~\cite[Def.~4.13]{hmsty25}, an
$(L,\alpha,p,q)$ computational AWEC has $\Pr[E=1]=1/2$ and satisfies
\begin{align}
 \Pr[|A-B|>L\mid E=0]&\le\alpha,\label{eq:agree}\\
 |\Pr[T(V_A)=1\mid E=0]-\Pr[T(V_A)=1\mid E=1]|&\le p,\label{eq:left}\\
 \Pr[|F(V_B)-A|\le1000L\mid E=1]&\le q.\label{eq:right}
\end{align}
The bounds hold eventually for each pair of allowed test families.
The tests have independent private coins. For every fixing of those
coins there must be a common polynomial bound on the size of the
Boolean test $T$ and the length and per-bit circuit size of the signed
integer $\rnd(F)=\lfloor F+1/2\rfloor$. Success in~\eqref{eq:right}
uses the original prediction. This covers the usual efficient
fixed-point predictors. The parties follow the protocol.

\begin{theorem}[Fourth-root reduction]\label{thm:ot}
Fix $\varepsilon\ge0$ and $0<\xi<1$. Put
\begin{equation}\label{eq:schedule}
 \begin{gathered}
 s=\lceil e^{\varepsilon/2}\rceil,\qquad C_0=(32000\cdot10^{26})^2,
 \qquad L=\left\lfloor\left(\frac{n}{C_0s^6}\right)^{1/4}\right\rfloor,\\
 m=(10^{13}sL)^2,\qquad k=4m .
 \end{gathered}
\end{equation}
Suppose the source satisfies~\eqref{eq:cdp} on both sides, and for
independent uniform $X,Y$ it eventually has
$\Pr[|O-\ip XY|>L]\le .001$.
One call followed by two messages gives an
$(L,.001,.001,.001)$ computational AWEC with polynomial overhead.
In particular it suffices to have the same success at any error
$\ell\le c e^{-3\varepsilon/4}n^{1/4}$, where
$c=1/(2(64C_0)^{1/4})$.
\end{theorem}

Indeed $s\le 2e^{\varepsilon/2}$, and the quantity before flooring
in~\eqref{eq:schedule} is at least two for
$n\ge 1024 C_0e^{3\varepsilon}$. Its floor then retains at least half
its value. The schedule only needs the fixed integer $s$ and integer
roots. For fixed $\varepsilon$, $L=\Theta_\varepsilon(n^{1/4})$
and $k=\Theta_\varepsilon(\sqrt n)$.

\paragraph{Consequence for OT.}
Cr{\'e}peau and Kilian~\cite{ck88} obtained OT from a binary symmetric
channel. Later work studied weaker transfer primitives~\cite{dks99}
and channels whose crossover probability can vary adversarially
within an interval~\cite{dfms04}. Here even a successful delivery
gives Bob only an approximation to Alice's integer.

For polynomial-time sources the resulting channel meets the efficient
adversary requirements of~\cite[Cor.~4.15]{hmsty25}. Their conversion
to a weak erasure channel gives $(.002,.001,.522)$, since
$1/2+2(.001+.01)=.522$. As $44(.002+.001)=.132<1-.522$,
the amplification theorem~\cite[Thm.~4.19]{hmsty25}, building
on~\cite{wul07,wul09}, gives semi-honest computational OT.
We invoke these published results only for this consequence.

\subsection{Protocol and finite budgets}\label{sec:wrapper}

Write $\clip_n$ for projection onto $[-n,n]$. The auxiliary coins for the mask, erasure and refreshes
are mutually independent and independent of the inputs and source tapes. Pad
substrings to length $n$ with a fixed public sign.
\begin{enumerate}
\item Alice and Bob independently sample uniform sign vectors $X,Y$
and run the source. Alice samples a uniform subset $H\subseteq[n]$
by fair independent membership bits. She sends $(H,X_{H^c})$.
\item Bob samples a fair bit $E$. He reserves $k$ words of
$w=14+2(\lfloor\log_2 n\rfloor+1)$ bits each and a vector of $n$
fresh signs, even if unused.
\begin{itemize}
\item If $E=0$, set $\widehat Y=Y$ and output
$\displaystyle B=\clip_n\bigl(\clip_n(\rnd(O))-
\sum_{i\notin H}X_iY_i\bigr)$.
\item If $E=1$, output $\botout$. Interpret each word modulo $n$
as a location using zero-based indexing. At each location hit at least
once, replace $Y_i$ by fresh sign $i$, leaving other signs unchanged.
Call the resulting vector $\widehat Y$.
\end{itemize}
Bob sends $\widehat Y_H$ in either branch.
\item Alice outputs $A=\sum_{i\in H}X_i\widehat Y_i$.
\end{enumerate}
This uses $3n$ additional communication bits and $4n+kw+1$ random
bits including the inputs. Each party retains its full tape. Repeated
locations, hidden locations and equal replacement signs explain why
$k$ can exceed the number of actual changes in the message.

\paragraph{Agreement.}
Both the true full sum and its radius-$L$ endpoints are integers.
When the estimate is in this interval, rounding stays inside it.
The inner projection cannot increase the error relative to the full
sum, subtraction translates the target to the partial sum, and the
outer projection again cannot increase error. Independence of $E$
proves~\eqref{eq:agree}.

\paragraph{An ideal law for locations.}
Let $U=2^w$. For analysis on erasure, first choose each location
uniformly and then choose the raw word uniformly among all preimages.
The conditional word distributions are exactly the real ones. Each
location has either $\lfloor U/n\rfloor$ or $\lceil U/n\rceil$
preimages, so the joint distance for all $k$ draws, including their
raw words, is at most $kn/U\le 10^{-4}$, as $U\ge10^4n^2$ and
$k\le n$. We pay this once per erasure statistic. Sampling locations
uniformly and discarding the words would change Bob's experiment.

\paragraph{Numerical regime.}
In the proof take any $L\ge1$ with $C_0s^6L^4\le n$ and define
$m,k$ as above. Set $b=s^2$ and $u_0=10^{-4}$. We may weaken the
privacy multiplier to $b$. Direct substitution gives
\begin{equation}\label{eq:fit}
 (8000ks)^2=C_0s^6L^4\le n,\qquad
 k\ge10^{12},\qquad k\delta\le1/8000,\qquad \delta\le u_0 .
\end{equation}
All subsequent bounds at a fixed length require privacy for the
specified tests at that length. Even $s=L=1$ requires
$n\ge1.024\cdot10^{61}$ and $k=4\cdot10^{26}$. This example describes
the arithmetic of the schedule alone. Matching the two exponents
concerns $\varepsilon>0$. The parameters are sufficient for an
asymptotic implication. They give neither a useful
deployment size nor a numerical onset for computational privacy.

\subsection{Alice sees a signed average over masks}\label{sec:alice}

Fix Alice's input $x$ and her test coins. Write $W(y)=W_A(x,y)$.
For a fixed record $v$ and a candidate vector $y$, let $f(H,y,v)$
be her Boolean test on the view completed with mask $H$ and message
$y_H$. This includes her outgoing message and output. At fixed $H,v$,
changing $y$ outside $H$ has no effect.

Let $K$ refresh one uniformly chosen position of $y$ with a fair sign.
For functions of $(H,y,v)$ it acts as
\[
 Kf(H,y,v)=\frac1{2n}\sum_i\bigl(f(H,y,v)+f(H,y^{(i)},v)\bigr).
\]
Conditional on a list of locations, only the last refresh of each
distinct position matters for the message. Those last signs are
independent and uniform. Thus the ideal erased acceptance for Alice
uses $K^kf$. The equality here concerns Alice's view only.
Define
\[
 G=\frac1k\sum_{j=0}^{k-1}K^jf,\qquad
 g_i(y,v)=\E_H[G(H,y,v)\mid i\in H]-\E_H[G(H,y,v)\mid i\notin H].
\]
Use independent uniform $y,i$ in two laws $P,Q$. In $P$ take
$v\leftarrow W(y)$ and in $Q$ take $v\leftarrow W(y^{(i)})$.
Write $g=g_i(y,v)$.

\begin{lemma}[Signed comparison]\label{lem:signed}
The nonerased minus ideal erased acceptance is
$\frac k4(\E_P g-\E_Q g)$ and $\E_P g^2\le1/n$.
\end{lemma}
\begin{proof}
The telescope is $f-K^kf=k(I-K)G$. Every $K^jf$ retains visibility
on $H$ since the same refreshes can be coupled on two agreeing inputs.
Consequently
\[
 \E_H[G(H,y,v)-G(H,y^{(i)},v)]
 =\tfrac12\bigl(g_i(y,v)-g_i(y^{(i)},v)\bigr).
\]
Indeed the conditional means off $H$ cancel in both expressions.
Averaging the second score and relabeling $y^{(i)}$ as $y$ gives $Q$.
The other factor $1/2$ comes from $I-K$.

For fixed $y,v$, the functions $2\mathbf 1_{\{i\in H\}}-1$ are
orthonormal. Their coefficients in $G-1/2$ are $g_i/2$.
Bessel's inequality on the Boolean cube~\cite{odonnell14} yields
$\sum_i g_i^2\le4\E_H[(G-1/2)^2]\le1$.
In $P$ the index is independent of $(y,v)$, giving the claim.\qed
\end{proof}

\begin{lemma}[Efficient comparison]\label{lem:tail}
For $t=1/(16000k)$, $N=(8000k(1+b))^2$ and
$\beta=1/\sqrt{2N}$, the absolute ideal gap is at most
\begin{equation}\label{eq:gap}
 \frac k4\left(\frac1{\sqrt n}+2t+\delta+(1+b)\beta\right)
 \le 1/5000 .
\end{equation}
\end{lemma}
\begin{proof}
The score need not be efficiently computable. To estimate either
conditional mean, sample a mask with the designated membership, a
uniform $j\in\{0,\ldots,k-1\}$, and $j$ refreshes. Evaluate $f$ using
the fixed record. Subtract two independent averages of $N$ such
trials, one for each membership. The result $\widehat g$ is unbiased
with variance at most $1/(2N)$ for every fixed $i,y,v$.

Let $\psi(z)=(|z|-t)_+$. For fixed $i,y$ and trial coins, every
threshold of $\psi(\widehat g)$ is a Boolean comparison of integer
counts on the single live record. It has polynomial size, since
$k,N$ are polynomial and all auxiliary strings can be fixed as advice.
A $[0,1]$-valued function is the average of its threshold indicators.
Here only finitely many distinct tests occur, with thresholds on
the rational grid of possible values. Apply~\eqref{eq:cdp} from
$y^{(i)}$ to $y$, then average thresholds and coins. Since $\psi$ is
1-Lipschitz,
\[
 \E_Q\psi(g)\le b\E_P\psi(g)+\delta+(1+b)\beta .
\]
By $(|z|-t)_+\le z^2/(4t)$ and Lemma~\ref{lem:signed},
$b\E_P\psi(g)\le b/(4tn)\le t$, using~\eqref{eq:fit}.
Now $\E_Q|g|\le t+\E_Q\psi(g)$, while
$\E_P|g|\le1/\sqrt n$. Substitution proves~\eqref{eq:gap}, since each
of the four terms in parentheses times $k$ is at most $1/8000$.\qed
\end{proof}

\paragraph{Separating the two gains.}
Applying privacy directly to $|\widehat g|$ would give the leading
term $k(1+b)/(4\sqrt n)$ in the gap. This already suffices for the
new dimension exponent at fixed $\varepsilon$. The cutoff improves
the dependence on privacy. Before substituting $t$, the same proof
for any $t>0$ gives
\[
 |\gap|\le\frac k4\left(\frac1{\sqrt n}
       +t+\frac{b}{4tn}+\delta+(1+b)\beta\right).
\]
The middle pair is minimized at $t=s/(2\sqrt n)$ with value
$s/\sqrt n$. This optimization is analytical. A threshold test
only compares a finite tally to a fixed integer. For the explicit
schedule we used the rational $1/(16000k)$ to obtain a common
budget at every fitting length.

Average over $x$ and test coins. Adding $u_0$ for the raw words
bounds~\eqref{eq:left} by $.0003$. The use of a single test record
is essential here. An empirical estimate based on many fresh source
executions would incur a different privacy cost.
\subsection{Bob cannot predict the refreshed sum}\label{sec:bob}

We prove~\eqref{eq:right} by converting success on the erased branch
into a Boolean test on Bob's source record. We first expose the fresh
inner product, then reconstruct one missing sign from a predictor
for it. The argument works with the estimate, raw location words
and unused signs all present in Bob's view.

Classical reconstruction recovers many database entries from noisy
subset sums~\cite{dn03}. Variants tolerate a fraction of inaccurate
answers~\cite{dmt07} or improve decoding efficiency~\cite{dy08}.
Here a predictor need only succeed with probability just above $.001$.
As in~\cite[Thm.~5.5]{hmst22}, it suffices to infer a single sign
given the others. We control the errors of this inference by letting
the test abstain. All its trials reuse the same source record.

\paragraph{Exposing a block.}
Under the ideal location law the probability that fewer than $m=k/4$
distinct locations in $H$ are hit is at most
\begin{equation}\label{eq:occupation}
 k^2/n+4/k\le u_0.
\end{equation}
Indeed the first term covers any collision. Conditional on distinct
locations, the number in $H$ has mean $k/2$ and variance $k/4$, giving
the second term by Chebyshev.

On the complementary event fix the locations, compatible raw words,
mask, $Y=y$ and predictor coins. Select $m$ distinct hit positions
in $H$ by a fixed rule, calling the block $I$. Fix the fresh signs
outside $I$. All these choices are independent of $X$ and the source
coins. Write $z=X_I$ in block order and $S$ for the remaining $m$
uniform fresh signs. Then
\[
 A=C+\ip zS,\qquad C=\sum_{i\in H\setminus I} X_i\widehat Y_i .
\]
For fixed $X=x$ and $v=W_B(x,y)$, define
$f(S)=\rnd(F(V_B(S)))-C$. Given $x$ outside $I$ and $v$, the test can
construct the complete erased view for any $S$. It can also compute
$C$ using this advice. In particular, no sign in $z$ is needed to
evaluate $f$. This is a property of the test on $v$, even though
the \emph{distribution} of $v$ depends on $z$.

Put $R=1000L+3$, $e(S)=f(S)-\ip zS$, and define
\[
 p_0=\Pr_S[|e(S)|\le1000L],\qquad p_1=\Pr_S[|e(S)|<R].
\]
An unrounded success implies the event defining $p_0$ by the integer
endpoints of the interval. Both probabilities can vary with $(x,v)$.

\begin{lemma}[Omitting one sign]\label{lem:clip}
Let $\varphi(t)=\clip_R(t)/R$. For each $j\in[m]$ define
\[
 e_j(S)=f(S)-\sum_{i\ne j}z_iS_i,\qquad
 \mu_j=\E_S[S_j\varphi(e_j(S))].
\]
For $D>0$, if $p_1\ge DR/\sqrt m$, then
$z_j\mu_j\ge D/(2\sqrt m)$ except on a fraction at most $4/D^2$
of the coordinates.
\end{lemma}
\begin{proof}
For every integer $t$ and sign $a$, monotonicity and the slope
inside the clipping interval give
\[
 a\bigl(\varphi(t+a)-\varphi(t)\bigr)
 \ge \mathbf 1_{\{|t|<R\}}/R .
\]
Apply this with $a=z_jS_j$ and $t=e(S)$, since $e_j=e+z_jS_j$.
It follows that
\[
 z_j\mu_j\ge p_1/R+z_j c_j,\qquad c_j=\E_S[S_j\varphi(e(S))].
\]
The signs $S_j$ are orthonormal, so $\sum_jc_j^2\le\E\varphi(e)^2\le1$.
Each exceptional coordinate costs more than $D^2/(4m)$ in this sum.\qed
\end{proof}

\paragraph{A test that may abstain.}
The lemma gives a bias when $p_1$ is large. A test that always
answers could be wrong on nearly every other record. To decide whether
to answer without using $z_j$, observe that
\begin{equation}\label{eq:gate}
 p_0\le q_j:=\Pr_S[|e_j(S)|\le 1000L+1]\le p_1 ,
\end{equation}
because the omitted summand has magnitude one. Take
\[
 D=2^{20}s,\qquad \eta_0=\frac{u_0}{100(1+b)},\qquad
 h_0=\frac{D}{8m\sqrt m},\qquad N(t)=\left\lceil\frac1{\eta_0t^2}\right\rceil.
\]
We have $DR/\sqrt m\le2u_0$ by $R\le1003L$ and
$\sqrt m=10^{13}sL$. Also $4/D^2\le\eta_0$ as $b=s^2\ge1$.

Choose $j$ uniformly in the block. The decoder is given $v$ and
$x$ with the corresponding input sign withheld.
\begin{enumerate}
\item Estimate $q_j$ on $N(u_0/2)$ independent queries. Abstain if
the empirical frequency is less than $3u_0$.
\item Independently estimate $\mu_j$ on $N(h_0)$ queries. For each
query use a fresh $S$ and a uniform integer $a\in\{0,\ldots,R-1\}$.
Return the sign of the mean of
\[
 S_j\operatorname{sgn}(e_j(S))\mathbf 1_{\{a<|e_j(S)|\}},
\]
breaking ties toward $+1$.
\end{enumerate}
The trit in the second step has expectation $\mu_j$. Each empirical
mean deviates from its expectation by more than the specified
tolerance with probability at most $\eta_0$ by Chebyshev. These
sample counts are polynomial, even for the conservative tolerance
$h_0$. Each sample uses one evaluation of the rounded predictor on
the \emph{same} record with a different completion. For fixed sample
tapes the computation uses only polynomial-length signed arithmetic,
integer comparisons and counts. Thus the event of answering a fixed
target sign is a Boolean circuit covered by CDP.

\paragraph{Comparison to a neighbor.}
At each fixed $(x,v)$ the probability of a wrong answer, averaged
over $j$ and the tapes, is at most $2\eta_0$. If $p_1<2u_0$ the gate
passes with probability at most $\eta_0$ by~\eqref{eq:gate}.
Otherwise the exceptional fraction in Lemma~\ref{lem:clip} is at
most $\eta_0$, and on any remaining coordinate an accurate second
estimate has the correct sign since $h_0<D/(2\sqrt m)$. When
$p_0\ge4u_0$ the gate also passes with probability at least
$1-\eta_0$, so the correct probability is at least $1-3\eta_0$.

Suppose prediction success averaged over $x,v,S$ for this fixed
block and outside data is at least $8u_0$. Then $\E p_0\ge8u_0$,
so $\Pr[p_0\ge4u_0]\ge4u_0$. Averaging the decoder probabilities gives
\begin{equation}\label{eq:decoder}
 P_{\rm correct}\ge4u_0(1-3\eta_0),\qquad P_{\rm wrong}\le2\eta_0 .
\end{equation}
Fix $x,j$ and the sample tapes. Test whether the decoder answers
the fixed target $z_j$ on the live record. Flip the corresponding
coordinate of $x$ in the source execution, retaining the same target
and the same decoder. The advice for the decoder is unchanged because
the coordinate was withheld. Under the flipped input, accepting
means answering incorrectly. Relabel the uniform $x$ by this flip
for each $j$ and average~\eqref{eq:cdp} for Bob. This yields
$P_{\rm correct}\le bP_{\rm wrong}+\delta$, whereas~\eqref{eq:decoder}
gives $P_{\rm correct}-bP_{\rm wrong}>3u_0\ge\delta$.

The occupied case therefore costs at most $8u_0$. Averaging the
fixed data and adding~\eqref{eq:occupation} and the raw-word distance
gives $8u_0+u_0+u_0=.001$. The agreement bound and Alice's comparison
now complete the proof of Theorem~\ref{thm:ot}.\qed

\paragraph{The two budgets.}
The reconstruction needs $DR/\sqrt m\le 2u_0$ with $D$ proportional
to $s$ and $R$ proportional to $L$. Thus the proof allocates order
$s^2L^2$ refresh draws. The mask comparison allows order $\sqrt n/s$
draws. Equating these two scales gives the sufficient radius
$n^{1/4}/s^{3/2}$. Neither calculation rules out a better protocol.
The next section obtains a converse by measuring \emph{actual edits}
on a different source, without assigning any draw budget to Bob.
\section{A matching limit for adaptive rewriting}\label{sec:adaptive-wrapper}

Can choosing the edits after seeing the estimate improve the exponent?
We construct an ideal source on which, at sufficiently large $L$,
concealing Alice's answer requires changing more than $L^2$ signs
with high probability. Alice can detect frequent changes of this
size when the standard deviation of her calibration statistic is small
compared with $L^2$. We transfer the two tests to protocols without
needing to transfer the edit count. The two tests concern the \emph{same} edits,
even when Bob uses his entire view to choose them.

The direction of the reduction matters for interpreting this bound.
Khurana, Maji and Sahai~\cite{kms14} limit the accuracy of private
Boolean protocols built from key agreement by fully black-box
constructions. Here the private protocol is the resource. We restrict
the messages and output of the construction that uses it, while
allowing the rewrite to inspect the source program.

\paragraph{One-call wrappers.}
Run the source once with uniform independent inputs $X,Y$.
Alice samples a public mask $H\subseteq[n]$ independently of the
execution and sends $(H,X_{H^c})$. Coordinates of $H$ may be arbitrarily
correlated. Bob draws an independent fair erasure bit. On nonerasure
he returns $Y_H$. On erasure he returns $\widehat Y_H$ computed from
$Y$, his estimate $O$, his complete source view, $H$, $X_{H^c}$ and
fresh coins. He outputs $\botout$ on erasure. His other output plays
no role in the bound. With $\widehat Y_H=Y_H$ on nonerasure, Alice
always outputs
\[
 A=\sum_{i\in H}X_i\widehat Y_i.
\]
We initially fix one mask
law per length across all legal programs. Write $h=|H|$ and
$M=\E[h(1-h/n)]$.

\paragraph{Universality.}
Fix $\varepsilon>0$ and $0<\xi<1$. The dimension $n$ is polynomially bounded in $\kappa$.
Fix a common public integer target $L=L(\kappa)\ge1$ for all sources,
which need not follow the schedule in~\eqref{eq:schedule}.
A legal source meets complete-view $(\varepsilon,\xi e^\varepsilon/n)$-CDP
and eventually estimates the inner product within $L$ with probability
at least $.999$ on uniform independent inputs. Its views can contain
private outputs. For each fixed public program, require polynomial-size
circuits for the rewrite bits on encoded Bob records, with a common
bound over all fixed auxiliary inputs, masks and wrapper tapes. For every such source
and every fixed pair of admissible nonuniform tests, require Alice's
absolute distinguishing gap and Bob's erased-branch probability of
predicting $A$ within $1000L$ to be at most $.001$ each, eventually
in $\kappa$. The onset may depend on the source and tests. The proof
uses only these two AWEC guarantees.

\paragraph{Implementation hypothesis.}
Assume a legal fallback source and closure of source programs under
public tests of $L$ against a fixed threshold. Assume also that the
finite-bit calibration functionality below admits semi-honest
evaluation with joint-output simulation for the tests specified in
Section~\ref{sec:quarter-calibration}. A joint test in the simulation guarantee
may see the outputs of \emph{both} parties alongside Bob's view. Bob
himself only receives his own output and view. The finite inequalities
below hold directly in the ideal experiment.

\begin{theorem}[Mask moment bound]\label{thm:adaptive-wrapper-r3}
Under the implementation hypothesis, every universal wrapper in this
class satisfies, for all sufficiently large $\kappa$,
\begin{equation}\label{eq:adaptive-barrier-r3}
 1000L<n,\qquad
 L^4\le B_\varepsilon(1+M)\le B_\varepsilon(1+n/4).
\end{equation}
The constant depends only on $\varepsilon$. Even if the mask law
depends on the public program, the dimension bound
$L=O_\varepsilon(n^{1/4})$ holds.
\end{theorem}

For a fixed size $h_*$ the moment is $h_*(1-h_*/n)$. For independent
Bernoulli$(\theta)$ membership it is $(n-1)\theta(1-\theta)$, by
counting ordered pairs in $H\times H^c$ and dividing by $n$. Thus a
uniform mask gives $(n-1)/4$, while the full mask permits only bounded
$L$ and an empty mask lets Bob predict perfectly. Theorem~\ref{thm:ot}
attains the fourth-root exponent using a uniform mask. The restriction
here concerns universality within the displayed message and output
rules.

\subsection{One source for prediction and detection}

Choose rationals $1/2<u<1$ and $0<a<1$ with
$u/(1-u),a^{-2}\le e^{\varepsilon/4}$. Set $r=2u-1$ and fix
an integer $\ell_0\ge1$ with $a^{\ell_0}\le10^{-6}$. These choices depend
only on $\varepsilon$. Independently sample signs $B_i$ with
$\Pr[B_i=1]=u$, two noises $N_s,N_{\rm IP}$ with mass proportional to
$a^{|z|}$ on the integers $[-\Lambda,\Lambda]$, and $U_L$ uniform on
the integers $[-\lfloor L/2\rfloor,\lfloor L/2\rfloor]$.
The ideal functionality gives Alice $(Q,G)$ and Bob $O$, where
\begin{equation}\label{eq:calibration-outputs}
 \begin{gathered}
 Q_i=Y_iB_i,\qquad G=\sum_{i=1}^nB_i+N_s,\\
 O=\operatorname{clamp}_{[-n,n]}\bigl(\ip XY+N_{\rm IP}+U_L\bigr).
 \end{gathered}
\end{equation}
The cutoff $\Lambda$ is specified in Section~\ref{sec:quarter-calibration}.
The extra uniform noise allows error on the scale of $L$.
For $L\ge 2\ell_0$ the probability $\alpha$ of error exceeding $L$ is at
most $a^{\ell_0}$.

In the ideal experiment Bob's simulated view uses only $(Y,O)$ and
independent coins. Hence his edit set
$J=\{i\in H:\widehat Y_i\ne Y_i\}$ in the erased branch is independent
of the private signs and $N_s$. It can still depend on the hidden
coordinates of $X$ through $O$. Write $d=|J|$ and $\tau=1000$.

\begin{lemma}[Prediction]\label{lem:adaptive-bob-r3}
Let $P=O-\sum_{i\notin H}X_iY_i$. For $h>0$ Bob predicts
$\widehat A=\lfloor(1-2d/h)P+1/2\rfloor$, and otherwise predicts zero.
His ideal success probability $q$ satisfies, for every $\mu\ge0$,
\begin{equation}\label{eq:adaptive-bob-r3}
 q\ge\Pr[d\le\mu]-\alpha-\frac{4\mu}{(\tau-2)^2 L^2}.
\end{equation}
\end{lemma}

\begin{proof}
Put $\chi_i=X_iY_i$ and $S=\sum_{i\in H}\chi_i$. Let $\mathcal C$ consist of
$Y,H,X_{H^c},S,O$ and the simulator and wrapper coins. Conditioning on $\mathcal C$ fixes $J$.
The $\chi_i$ on $H$ remain uniformly arranged subject to their sum
$S$, since the conditional law of $O$ depends on them only through $S$.
Thus the signs on $J$ form a sample without replacement. General
concentration bounds are available for such samples~\cite{bm15}.
Here the exact second moment suffices.
For $h>1$ each sign has conditional variance $1-(S/h)^2$ and distinct
signs have covariance equal to minus this quantity divided by $h-1$,
as their sum is fixed. Thus
\[
 \omega=\sum_{i\in J}\chi_i-\frac dh S,\qquad
 \E[\omega\mid\mathcal C]=0,\qquad
 \E[\omega^2\mid\mathcal C]=
 \frac{d(h-d)}{h-1}\bigl(1-(S/h)^2\bigr)\le d.
\]
For $h=1$ the centered sum is zero and for $h=0$ prediction is exact.
Since $A=(1-2d/h)S-2\omega$ when $h>0$, on source success
$|A-\widehat A|\le L+1+2|\omega|\le 2L+2|\omega|$.
On the layers with $d\le\mu$, conditional Chebyshev bounds the
probability of $2|\omega|>(\tau-2)L$ by the last term
in~\eqref{eq:adaptive-bob-r3}. Averaging and charging the source
failure probability once proves the claim.\qed
\end{proof}

\begin{lemma}[Detection]\label{lem:adaptive-alice-r3}
Write $v=\operatorname{Var}(N_s)$ and
$V=(1-r^2)M+v\,\E[(h/n)^2]$. For $\mu>0$ Alice declares erasure if
\[
 \Phi=\sum_{i\in H}Q_i\widehat Y_i-\frac hn G\le-r\mu/2.
\]
Her erased minus nonerased acceptance probability $p_\mu$ satisfies
\begin{equation}\label{eq:adaptive-alice-r3}
 p_\mu\ge \Pr[d\ge\mu]-\frac{8V}{r^2\mu^2}
                         -\frac{4(1-r^2)}{r^2\mu}.
\end{equation}
\end{lemma}

\begin{proof}
Couple the branches using the same inputs, mask and source coins.
The nonerased statistic is
$\Phi_0=\sum_i(\mathbf 1_{i\in H}-h/n)B_i-(h/n)N_s$.
Conditional on $H$, its sign coefficients sum to zero and their
squared sum is $h(1-h/n)$. Thus $\Phi_0$ has mean zero and variance
$V$. The subtraction of $G$ removes the fluctuation of the common
sign average, which matters most for masks close to $[n]$.

On erasure $\Phi=\Phi_0-2\sum_{i\in J}B_i$. Given $J$ with
$d\ge\mu$, the latter sum of signs has mean $rd$ and variance
$(1-r^2)d$. It falls below $rd/2$ with probability at most
$4(1-r^2)/(r^2\mu)$. Otherwise $\Phi_0\le r\mu/2$ guarantees detection
when $d\ge\mu$. Each of the events $\Phi_0>r\mu/2$ and
$\Phi_0\le-r\mu/2$ costs at most $4V/(r^2\mu^2)$ by Chebyshev.
The first contributes to missed detections and the second bounds false positives.
A union bound suffices throughout.\qed
\end{proof}

\paragraph{Why private calibration matters.}
If Bob were also given $Q$, he could recover every $B_i=Y_iQ_i$.
Flipping signs in pairs with opposite $B_i$ would leave $\Phi$
unchanged. Thus the privacy of the calibration output is essential
to this detector. The witness relies on the class of sources allowing
private auxiliary outputs. It does not directly cover a restriction
to sources with only public outputs.

\subsection{The finite inequality and the exponent}

Taking $\mu=L^2$ in Lemma~\ref{lem:adaptive-bob-r3} gives
\begin{equation}\label{eq:many-edits-r3}
 1-\alpha-q-4/998^2\le\Pr[d>L^2]\le\Pr[d\ge L^2].
\end{equation}
Apply Lemma~\ref{lem:adaptive-alice-r3} at the same threshold. With
$p=p_{L^2}$ we obtain
\begin{equation}\label{eq:adaptive-explicit-r3}
 \gamma r^2 L^4\le 8V+4(1-r^2)L^2,\qquad
 \gamma=1-\alpha-p-q-4/998^2.
\end{equation}
This inequality uses the actual probabilities in one ideal experiment.
It also holds with any upper bounds on those probabilities and the
signed gap. For $\gamma>0$ its upper root gives
\begin{equation}\label{eq:quarter-root}
 L^2\le
 \frac{4(1-r^2)+\sqrt{16(1-r^2)^2+32\gamma r^2 V}}{2\gamma r^2}.
\end{equation}
In particular, if $L\ge2\ell_0$ and $L^2$ exceeds this root with
$\gamma=1-a^{\ell_0}-.002-4/998^2$, then $p>.001$ or $q>.001$ for
the displayed ideal tests.

\begin{proof}[Proof of Theorem~\ref{thm:adaptive-wrapper-r3}]
The constant predictor zero succeeds surely if $n\le1000L$, since
$|A|\le n$. Applying universality to the fallback source proves
$1000L<n$ eventually. In particular $L$ is polynomially bounded.

Use a single source program that executes the calibration for
$L\ge2\ell_0$ and the fallback otherwise. Section~\ref{sec:quarter-calibration}
proves that this program is legal and transfers both detector
probabilities and the predictor probability to the ideal experiment
on the calibration lengths. Let $\eta$ bound each of these three
comparisons, including finite sampling. Eventually $\eta\le1/2000$.
Thus $p\le .001+2\eta$ and $q\le .001+\eta$. We may use
\[
 \gamma_{\rm real}=1-a^{\ell_0}-.002-4/998^2-3\eta\ge 1/2
\]
in~\eqref{eq:adaptive-explicit-r3} and~\eqref{eq:quarter-root}.
The same comparison holds at any individual calibration length
where these real guarantees and error bounds hold.

By $v\le\sigma^2=2a/(1-a)^2$ we have
$r^2 L^4\le16(M+\sigma^2)+8L^2$. If $r^2 L^2\le16$, then
$L^4\le256/r^4$. Otherwise absorb the last term to get
$L^4\le32(M+\sigma^2)/r^2$. The fallback lengths satisfy
$L^4<(2\ell_0)^4$. Therefore one may take
\[
 B_\varepsilon=(2\ell_0)^4+256/r^4+32(1+\sigma^2)/r^2 .
\]
The argument uses the mask law of the whole switched program. If laws
vary across programs, the moment bound applies to that one legal
program, and $h(1-h/n)\le n/4$ still yields the claimed dimension bound.\qed
\end{proof}

\paragraph{A finite example.}
Take $\varepsilon=4\log 2$ (natural logarithm), $\xi=1/48$,
$u=2/3$, $a=3/4$ and $\ell_0=49$.
Then $\delta=1/(3n)$, $r=1/3$, $a^{49}<10^{-6}$ and
$\sigma^2=24$. At $n=10^{10}$ the uniform mask gives
$V\le(8/9)(n-1)/4+24$. Suppose at this length the two real secrecy
bounds hold for the displayed tests and each comparison costs at
most $1/2000$. For $L\ge98$ we have $\gamma_{\rm real}>.996$.
Substitution in~\eqref{eq:quarter-root} gives $L^2<634^2$.
For instance, at $L=634$ the left side
of~\eqref{eq:adaptive-explicit-r3} exceeds $1.788\cdot10^{10}$,
while the right side is below $1.778\cdot10^{10}$.
Thus any such integer radius is at most $633$, including the trivial
case $L<98$. The example specifies the comparison errors needed at
this length. An asymptotic simulation theorem alone does not supply
them at $n=10^{10}$.
\section{Implementing the calibration experiment}\label{sec:quarter-calibration}

We specify the evaluation hypothesis of
Theorem~\ref{thm:adaptive-wrapper-r3} and derive the three comparisons
used in its proof. We separate the sampling error of the finite
functionality from the computational error of its implementation.

\subsection{Privacy and accuracy of the ideal outputs}

Let $b=\lfloor\log_2 n\rfloor+1$ and choose a fixed integer $j\ge1$
with $2a^j\le\min\{1/50,\xi e^\varepsilon/2\}$. Use
$\Lambda=j+3b\ell_0+1$ in~\eqref{eq:calibration-outputs}. Since
$n<2^b$ and $a^{\ell_0}\le10^{-6}$,
\[
 \delta_0:=2a^{\Lambda-1}
 \le\frac{\min\{1/50,\xi e^\varepsilon/2\}}{n^3}
 \le\frac{\xi e^\varepsilon}{2n}.
\]
The cutoff may depend on $\xi$ while $u,a,\ell_0$ remain fixed.

The proof combines randomized response~\cite{warner,dr14} and geometric
noise~\cite{grs09}. On neighboring $Y,Y'$ the pointwise ratio of the
probabilities of a fixed $Q$ is at most $u/(1-u)$. Given $Q$, the
score before adding $N_s$ equals $\ip QY$ and changes by two. On
overlapping supports the conditional likelihood ratio for $G$ is
at most $a^{-2}$. At most two boundary values are missing from the
other support, each of mass at most $a^{\Lambda-1}$. Averaging this
boundary loss under the first law of $Q$ shows that $(Q,G)$ has
multiplier at most $[u/(1-u)]a^{-2}$ and additive loss $\delta_0$.
Bob's unpadded noisy inner product has multiplier at most $a^{-2}$
and loss $\delta_0$ for a flip in $X$. Adding the independent pad and
clamping preserve both bounds. Each multiplier is at most
$e^\varepsilon$. Simulating a view from its owner's input and outputs
is further postprocessing.

The untruncated symmetric geometric law has mass
$(1-a)a^{|z|}/(1+a)$ at $z$. Its mean is zero, its variance is
$\sigma^2=2a/(1-a)^2$ by summing the second moment, and its two-sided
tail beyond $\ell_0$ is $2a^{\ell_0+1}/(1+a)\le a^{\ell_0}$.
Conditioning on $|z|\le\Lambda$ preserves symmetry and can only decrease
the second moment and this tail. Thus $v\le\sigma^2$.
If $L\ge2\ell_0$, the event $|N_{\rm IP}|\le\ell_0$ implies
$|N_{\rm IP}+U_L|\le L$ and clamping cannot increase error. This
establishes $\alpha\le a^{\ell_0}$ separately for every input pair.

\subsection{A finite-bit functionality}

Balcer and Vadhan~\cite{bv19} study the privacy guarantees achievable
with finite random bits and bounded running time. Our transfer needs
a bound on the sampling error of the \emph{joint} output, since a
single test can use both the calibration count and Bob's estimate.

For a rational $a=A_0/D_0$, use integer weights
$A_0^{|z|}D_0^{\Lambda-|z|}$ for $-\Lambda\le z\le\Lambda$.
For $u=p_u/q_u$ give signs $+1,-1$ weights $p_u,q_u-p_u$,
respectively. Give each point on the pad support weight one. Let $w$ be the
maximum binary length of the three table totals. The geometric total
is at most $(2\Lambda+1)D_0^\Lambda$, and the pad has at most $L+1$
points. Thus the tables, including all cumulative weights, have
polynomial size once $n,L$ are polynomially bounded.

For each of the $n+3$ independent draws, reduce a uniform
$(w+\kappa^2)$-bit word modulo its table total $D$ and locate the
result in the cumulative intervals. Each residue has either
$\lfloor 2^{w+\kappa^2}/D\rfloor$ or $\lceil 2^{w+\kappa^2}/D\rceil$
preimages. The statistical distance from a uniform residue is at most
$D/2^{w+\kappa^2}\le2^{-\kappa^2}$. Replacing draws one at a time bounds
the discrepancy of any $[0,1]$-valued test on the joint outputs and
simulated view by
\begin{equation}\label{eq:calibration-sampling}
 \rho(\kappa)=(n+3)2^{-\kappa^2}.
\end{equation}
Call the functionality using these draws $\mathcal F_{\rm bit}$.

\subsection{Joint-output evaluation and public switching}

\paragraph{Evaluation hypothesis.}
We follow the semi-honest simulation definition for randomized
functionalities~\cite[Def.~4.1]{lindell17} in distinguishing the
information given to the simulator from the outputs available to
the comparison test.
For each allowed rational calibration and its representation
with polynomial bit budget, assume $\mathcal F_{\rm bit}$ has
an implementation $U$ in the source class and local simulators
using coins independent of the functionality. Choose $U$ and the
simulators before the input sequences and tests. The argument uses
just the calibration chosen in Section~\ref{sec:adaptive-wrapper}. For every input
sequence $(x,y)$, assume the following comparisons against each fixed
allowed bounded test family, with negligible difference in acceptance
probability. Superscripts denote execution of $U$ or of
$\mathcal F_{\rm bit}$, respectively.
\begin{equation}\label{eq:joint-private-source-r3}
\begin{aligned}
 (Q^U,G^U,V_A^U)
   &\approx_c (Q^{\rm bit},G^{\rm bit},
                 \mathsf{Sim}_A(x,Q^{\rm bit},G^{\rm bit})),\\
 (Q^U,G^U,O^U,V_B^U)
   &\approx_c (Q^{\rm bit},G^{\rm bit},O^{\rm bit},
                 \mathsf{Sim}_B(y,O^{\rm bit})).
\end{aligned}
\end{equation}
The first line suffices for Alice's local CDP tests. The second
covers Bob's local CDP tests, checks of the estimate against bounded
integer targets, and the tests obtained by running the wrapper and
evaluating branch acceptance or prediction success from the joint
outputs and Bob's view. In particular, Alice's detector uses $(Q,G)$
and the message. Bob's simulator receives only $(y,O)$. Comparing
Bob's marginal view alone would leave the correlation with $(Q,G)$
unconstrained.

The source and test classes are parameters of the result. The
intended tests are polynomial-size nonuniform circuits. Local CDP
tests see a party's own view and outputs, with the input included in
the view. When a source branches on a public condition, the local
test on either active branch must be allowed for that branch. Wrapper
tests include constant prediction, rational thresholds on the
correlation and scaled aggregate, and the rounded prediction from the
edit fraction in Section~\ref{sec:adaptive-wrapper}. These arithmetic
tests have polynomial size for the displayed integer outputs. The
evaluation comparisons allow nonuniform hardwiring of input pairs
and independent wrapper coins.
A test for a program agreeing with $U$ whenever $L\ge 2k$, for a
fixed public integer $k$, may run with that program's full description
on those lengths and return zero otherwise. This permits an arbitrary
dependence of the rewrite on the description. These are the tests for
which we use the \texttt{SecureEvaluation} premise. We assume this
simulation property explicitly for the finite functionality. We do
not derive it from the existence of OT. It imposes no security
condition on the resulting wrapper.

\paragraph{Uniformity in the inputs.}
For one test family choose at each length the tuple of inputs and
allowed advice maximizing the absolute comparison error. These choices
form one sequence. Applying the hypothesis to it supplies a negligible
bound simultaneously for all such tuples, for this test family.
Adding~\eqref{eq:calibration-sampling} gives a negligible difference
$\nu$ from the exact ideal experiment. This argument takes no maximum
over test families.

\paragraph{Legality of the selected source.}
Let $F$ be the legal fallback and let $C$ be the program that selects
$U$ when $L\ge 2\ell_0$ and $F$ otherwise. The selection is public.
On the former lengths fix a CDP test and compare the two neighboring
input pairs to the simulated views. The ideal privacy inequality gives
real multiplier $e^\varepsilon$ and additive loss at most
\[
 \delta_0+(1+e^\varepsilon)\nu(\kappa)\le \xi e^\varepsilon/n
\]
eventually, by polynomial boundedness of $n$. The estimate test
against $\ip xy$ gives failure at most $a^{\ell_0}+\nu'(\kappa)\le .001$
eventually for its own negligible $\nu'$. On the remaining lengths the
fallback supplies both guarantees. Thus $C$ is a single legal source
even when the two regimes alternate infinitely often.

\paragraph{Transfer of the wrapper tests.}
Universality applies to the wrapper selected for $C$. On the lengths
when $C$ selects $U$, hardwire $x,y$ and the wrapper tape. From the
outputs and Bob's view in the second line of~\eqref{eq:joint-private-source-r3}
one can form the erased message, evaluate Alice's detector on either
branch and check Bob's prediction against Alice's partial sum.
Use the description of $C$ throughout, with the public guard
$L\ge2\ell_0$. The negligible error bounds are uniform in the hardwired
data for each of these three tests, so they survive averaging over
inputs and tapes. Their maximum $\eta$ tends to zero. Each acceptance
probability changes by at most $\eta$, hence their difference changes
by at most $2\eta$. Prediction success changes by at most $\eta$.
The ideal source error is known directly, which accounts for the
total loss $3\eta$ in the finite bound.
\section{What the formalization checks}\label{sec:artifact}

Barthe et al.~\cite{fcdp13} used EasyCrypt to verify privacy of a
two-party Hamming-distance protocol. SampCert~\cite{sampcert}
formalizes privacy mechanisms and discrete samplers in Lean.
At the other end of the reduction, Butler et al.~\cite{otcpp}
verified specific OT protocols in CryptHOL. Our forward proof takes
privacy and accuracy as hypotheses and constructs an AWEC.

We use Lean~4~\cite{lean4} and Mathlib~\cite{mathlib}, both pinned
to version 4.19.0. The following entry points are in
\texttt{FourthRoot.Quarter}. Each paragraph identifies a mathematical
obligation and what a reader must supply to use the result.

\paragraph{Forward reduction.}
The entry \texttt{forward} gives the sufficient real error bound,
while \texttt{at\_radius} uses the integer radius in~\eqref{eq:schedule}. Both require privacy of the original encoded source views,
accuracy and the growth conditions on the dimension. The mask identity,
empirical comparison and clipped reconstruction are proved internally.
The proof constructs Boolean probes on the original views, including
the arithmetic for the predictor. The source itself is an input to
the theorem. Its privacy is not established by testing sample runs.

\paragraph{Execution.}
\texttt{execution\_at\_radius} specializes the statement to a fixed
private-coin dialogue with a signed fixed-point output. It identifies
the two conditional experiments with executions on bit tapes.
\texttt{shape} and \texttt{mask\_law} check the messages, partial sum,
erasure flag and uniform mask used to compare the results.
These statements identify behavior. Transferring a complexity
assumption to a particular representation still requires appropriate
encodings and size bounds.

\paragraph{Converse.}
\texttt{sharp\_observed} concerns the actual probabilities in the
ideal experiment. \texttt{real\_root} accounts for the three simulation
errors. \texttt{converse} and \texttt{no\_faster} concern families of
implementations and tests. The evaluation hypothesis of
Section~\ref{sec:quarter-calibration} can be supplied as a
one-bit joint simulation guarantee together with circuit costs for
the relevant postprocessing (\texttt{Joint.secure}).
This stronger sufficient premise lets the comparing circuit see
$(Q,G,O)$ alongside either view, even on Alice's side where only
a projection is used. Each simulator still receives just the owner's
input and prescribed output. The alternative \texttt{Joint.converse}
requires circuit bounds for local privacy projections, reading the
output fields from Bob's joint record and computing the rewrite bits.
The proof builds the tests for the detector and predictor, including
rounding, comparisons and the public branch guard. The existence of
the implementation and simulators is external. The formalization
ends at AWEC on the constructive side. It does not verify an OT
implementation or the published channel amplification theorems.

\paragraph{Executable checks.}
A separate Python program replays both parties' tapes. A deliberately
nonprivate source transmits Alice's input to compute the exact sum.
For $n=3$, two two-bit location words and all tape pairs, the program
enumerates $131{,}072$ runs including collisions. A cross-check calls
Lean on 48 parameter schedules, $95{,}624$ nonerased rows for
$n\le4$ with half-integral estimates, and $65{,}536$ erased rows
of the small example. These are finite consistency checks. The
example uses small test parameters outside~\eqref{eq:fit}, and the
Python implementation has no general equivalence proof.

\paragraph{Checking the trust boundary.}
The proof audit replays the project declarations in a fresh Lean
environment with the pinned dependencies. It checks $2{,}376$
distinct project theorems in 91 modules and reports only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}
as axioms. The reconstruction lemma has a proof term in this audit. The
check cannot establish that a proposed source
satisfies the hypotheses or that an encoding matches a deployment.

\section{What would improve the exponent?}
The comparison in Section~\ref{sec:alice} leaves room for smaller
constants, but the converse uses only the signs that actually reach
Alice. Replacing sampling with a better adaptive rule for choosing those
signs cannot by itself give a universal improvement in the exponent.
A natural question is whether Bob can send a shorter description that
still lets Alice form an accurate value in the nonerased branch.
For such a message the statistic $\Phi$ may be unavailable. The
challenge is to prove agreement and both secrecy properties with the
same message format, while allowing all auxiliary outputs permitted
by source CDP.

What changes if the wrapper can call the source repeatedly?
OT capacity measures the asymptotic rate of transfer per use of a
noisy resource~\cite{nw08}. For binary symmetric channels, Suda et
al.~\cite{swy24} improve achievable rates by recursively emulating
erasures through interaction. In our setting one could instead ask
how the largest admissible inner-product error grows with the number
of calls. The one-call converse leaves this tradeoff open.

\end{document}